\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\usepackage{tabularx}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A 1.385-Approximation for Steiner Tree},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. Deterministic approximation and the hypergraphic partition LP.},
  pdfkeywords={Steiner Tree, Steiner problem in graphs, approximation algorithms, hypergraphic partition LP}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationtext.1}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationdisplay.1}{2211}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{uniontext.1}{22C3}
\pdfglyphtounicode{hatwide}{02C6}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\nextpage}[1]{\clearpage\markright{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\figtext}[2]{\begingroup\captionof{figure}{#2}\label{#1}\endgroup\smallskip}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\cc}{\mathcal C}
\newcommand{\lkA}{\mathsf A}
\newcommand{\lkB}{\mathsf B}
\newcommand{\lkC}{\mathsf C}
\newcommand{\lkE}{\mathsf E}
\newcommand{\ph}{\widehat w}
\newcommand{\tax}{\theta}
\newcommand{\tc}{\Theta}
\newcommand{\rc}{\rho}
\newcommand{\arm}[1]{\mathsf{#1}}
\newcommand{\code}[1]{\texttt{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A 1.385-Approximation for Steiner Tree\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 2
 \enspace$\cdot$\enspace 16 December 2026\par}
\end{center}
\begin{abstract}
We give a deterministic $1.385$-approximation for Steiner Tree in finite
undirected graphs with nonnegative rational edge costs. The running time
is polynomial in the binary input length. The cost bound holds against
the hypergraphic partition LP. The search maintains a tree of auxiliary
links between terminals. An edge serving $t$ links contributes the
$t$th harmonic number times its cost to the usual potential. We
subtract a rebate for groups of links whose ends can be moved together.
A three-stage exchange pays these rebates even when a single insertion
displaces links in many groups. To price insertions, we coordinate
local choices in a binary tree. A finite rational certificate and a
bound for all depths save $0.001306$ per unit cost relative to $\ln4$,
before the losses from cutting the tree and stopping the search.
The algorithm needs neither random bits nor an LP solution.
\end{abstract}

\section{Problem and result}
In the \emph{Steiner problem in graphs} \cite{DW}, the input specifies
a subset of vertices called terminals. The task is to find a minimum-cost
tree containing them. The tree may also use any other vertices of the
input graph. Write $\OPT$ for its cost. Write $L$ for the minimum of the
partition LP in Section~\ref{sec:lp}, with a column for every subset of at
least two terminals, priced at its minimum connection cost.

\begin{theorem}\label{thm:main}
There is a fixed deterministic polynomial bit-time algorithm for the
following problem. Given a finite undirected graph, nonnegative rational
edge costs and any terminal set, it reports infeasibility exactly when
no connection exists. Otherwise it outputs a tree of original edge IDs,
each charged once. Its cost $C$ satisfies
\begin{equation}\label{eq:main}
 C\ \le\ \lambda L\ \le\ \lambda\,\OPT,\qquad
 \lambda=\left(\ln 4-\frac{1306}{10^6}\right)
          \frac{1+10^{-6}}{1-10^{-6}}
 <1.38499114<\frac{277}{200}.
\end{equation}
Thus $C<1.385\,\OPT$ for $\OPT>0$, and $C=0$ for $\OPT=0$.
For every feasible fractional solution of cost $z$, including one
using physical full components, the same tree satisfies $C\le\lambda z$.
\end{theorem}

\noindent
Parallel edges, loops, repeated terminal names and isolated vertices are
allowed. With no terminals the output is empty, and with one terminal it
is that vertex alone. Since $\OPT\le C$, the theorem also gives
$\OPT\le\lambda L$, including when $L=0$. The constants are fixed
independently of the input and far too large for practical computation.

\lead{Proof outline}
We maintain a tree on the terminals. Its edges, called \emph{links},
are routed through the input graph. A replacement can move the ends
of old links as well as add new ones. We prove that each link has a
price that can be collected even if other links are removed in the
same step (Section~\ref{sec:trade}). At the stopping state these prices
define a lower bound from the partition LP
(Sections~\ref{sec:lp}--\ref{sec:fit}). To bound the cost of an insertion,
we choose where to claim rebates on a binary tree and show that all
the choices can be realized together
(Sections~\ref{sec:binary}--\ref{sec:joint}). Section~\ref{sec:time}
gives the bit bound and Section~\ref{sec:checks} describes the checks.

\nextpage{The gain}
\section{Where the gain comes from}\label{sec:intuition}

Consider one priced copy of a physical edge of cost $c$, used by
$t$ links of a tree on the terminals. Charging $c/t$ to each link
recovers the cost. Giving
the edge potential $cH_t$, where $H_t=\sum_{i=1}^t 1/i$ and $H_0=0$,
pays this charge whenever a link is removed. Removing two links together
pays an extra amount over their two shares
\begin{equation}\label{eq:extra}
 c\left(\frac{1}{t-1}-\frac1t\right).
\end{equation}
The question is how to spend it before knowing which links
will be removed. Paying it only on a joint deletion is of little use when
the final comparison calls for \emph{individual} link prices.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,link/.style={line width=1.15pt,ink},vtx/.style={circle,draw=ink,
 fill=white,inner sep=1pt,minimum size=5.2mm,font=\small},note/.style={font=\small\itshape,text=slate}]
 \foreach \k/\labeltext in {0/Current,5/After the request,10/After moving a link}{
  \begin{scope}[shift={(\k,0)}]
   \node[note] at (0,1.66) {\labeltext};
   \draw[link] (0,0)--(1.52,0);
   \ifnum\k=0 \draw[rust,line width=1.5pt] (0,0)--(-1.52,0);
   \else \draw[sea,dashed,line width=1.3pt] (0,1.03)--(-1.52,0);\fi
   \ifnum\k=10 \draw[sea,line width=1.4pt] (0,1.03)--(1.52,0);
   \else \draw[link] (0,1.03)--(0,0);\fi
   \node[vtx] at (-1.52,0) {$x$};\node[vtx] at (0,0) {$y$};
   \node[vtx] at (1.52,0) {$z$};\node[vtx] at (0,1.03) {$o$};
  \end{scope}}
 \foreach \a/\b in {2.0/2.9,7.0/7.9}
   \draw[-{Stealth[length=2mm]},slate] (\a,.48)--(\b,.48);
\end{tikzpicture}
\end{center}
\figtext{fig:mini}{Insert $ox$ (dashed) and remove $xy$. The retained link
$oy$ can now end at $z$ because $yz$ survives. In the old record a cut
isolating $y$ loses two of its three users. The new link $ox$ is billed separately.}

For a cost-one cut isolating $y$ in Figure~\ref{fig:mini}, the harmonic
drop after both changes is $H_3-H_1=5/6$. The requested link alone was
priced at $1/3$. The difference of $1/2$ consists of one extra share of
$1/3$ and the joint saving of $1/6$ in~\eqref{eq:extra}. A cut isolating $z$ can gain a user, so we cannot safely promise all
this to $xy$ in advance.

We give a rebate when a connection is inserted. Its value accounts
for the cost of the extra user and for the possibility that we must
move a different link. Figure~\ref{fig:fork} gives the configuration.
Figure~\ref{fig:pivot} works out a case in which the choice depends on
which side of a cut must be reconnected.

\subsection{Relation to earlier work}
Byrka, Grandoni, Rothvo\ss{} and Sanit\`a \cite[Section 5]{BGRS}
used a random witness tree in their analysis of iterative randomized
rounding, obtaining an expected ratio of $\ln 4+\varepsilon$ for
each fixed $\varepsilon>0$.
Goemans, Olver, Rothvo\ss{} and Zenklusen \cite[Theorem 2.5]{GORZ}
used splitting sets and matroids to round a given fractional solution
deterministically at a cost of at most $\ln4$ times its value. Traub and
Zenklusen \cite[Sections 3.2--3.3]{TZ} obtained the
$\ln 4+\varepsilon$ guarantee by non-oblivious local search.
We use their terminal tree, equal shares, harmonic potential and
whole-component insertions. Our search can also replace old records
whose links change endpoints. Its price argument uses the full set of
partition rows.

Hyatt-Denesik, Jabal Ameli and Sanit\`a \cite[Theorem 8]{HJS}
proved that the static Edge Witness Tree objective has a laminar
minimizer. Our insertion bound concerns the harmonic cost \emph{minus}
rebates that can be honored in subsequent exchanges. Such a rebate
may change as unrelated links disappear.

The component-budget problem of~\cite{SF} includes Steiner Tree at
budget one. We use its method of converting terminal tree prices into
partition bounds, its height reduction and its graph and machine
libraries. Here some prices can be negative. We avoid requesting such
links by pruning comparison trees before inserting them.

\lead{Concurrent work}
Ilya Hajiaghayi and Mohammad Hajiaghayi~\cite{HH} also use adaptive
witnesses to improve on $\ln4$. See the comparison on
page~\pageref{note:concurrent}.

\nextpage{The relaxation}
\section{The hypergraphic partition LP}\label{sec:lp}
Write $G=(V,E)$ for the input graph, $c_e$ for edge costs and $T$ for
the terminal set. Edges have distinct IDs and two specified ends. For
$F\subseteq E$, let $c(F)=\sum_{e\in F}c_e$. A tree on $Q\subseteq V$
may use additional vertices. We take its vertex set to consist of $Q$
and the endpoints of its edges. It must be connected and acyclic, with
the empty and singleton conventions of Theorem~\ref{thm:main}.

For now assume $T$ can be connected. Put
$\cc=\{Q\subseteq T:|Q|\ge2\}$ and let $c(Q)$, with a vertex-set
argument, be the minimum cost of a tree on $Q$. This tree may pass
through other terminals. For a partition $\pi$ of $T$ into nonempty
blocks define
\[
 \rho_\pi(Q)=\max\{0,\,|\{D\in\pi:D\cap Q\ne\varnothing\}|-1\}.
\]
We use the partition inequalities of K\"onemann, Pritchard and Tan
\cite{KPT}, in the unbounded form of Chakrabarty, K\"onemann and
Pritchard \cite[Fig.~4]{CKP}. The LP imposes no total-rank equality.
\begin{equation}\label{eq:lp}
 L=\min_{x\ge0}\left\{\sum_{Q\in\cc} c(Q)x_Q:
  \sum_{Q\in\cc}\rc_\pi(Q)x_Q\ge\rc_\pi(T)
  \quad\text{for every partition }\pi\right\}.
\end{equation}
The variables are real. If $|T|\ge2$, the column $T$ alone gives
$L\le\OPT$. A minimum is attained. Indeed, capping every coordinate at
$|T|$ preserves feasibility since each nonzero coefficient is at least
one, and cannot increase cost. If $|T|\le1$ the empty vector suffices
and $L=0$.

\begin{proposition}\label{prop:full}
In~\eqref{eq:lp} one may instead take a column for each \emph{full
component}, a physical tree with at least two leaves, all leaves in $T$
and no internal vertex in $T$. Use its actual cost and the rank of its
leaf set. Each formulation admits a conversion to the other without
increasing cost, and the minima coincide.
\end{proposition}
\begin{proof}
Combine full columns with identical leaf sets and reprice them at
$c(Q)$. The row sums are unchanged. This direction also works for a
finite list with repetitions or arbitrary connected supports for the
stated leaf sets.

Conversely, take a cheapest tree for $Q$ and prune leaves outside
$Q$. If a terminal $v\in T$ has degree at least two, split off one
incident branch, keeping its edge to $v$. Both resulting trees contain
$v$ and have strictly fewer edges. Their edge sets partition the old
one. Give each side its old requirements and $v$. For the new sets
$X,Y$, we have $Q\subseteq X\cup Y$ and $v\in X\cap Y$, so
$\rho_\pi(Q)\le\rho_\pi(X)+\rho_\pi(Y)$ for every $\pi$.
Recurse, pruning as needed and discarding pieces with at most one
requirement. Each remaining piece is full. Using this same decomposition
in every row and multiplying by $x_Q$ proves the other direction. Applying
it at an optimum proves attainment on the full side.
\end{proof}
\lead{The comparison we will use}
For a sequence of partitions $\pi_i$ and nonnegative numbers $\ell_i$,
put $A(Q)=\sum_i\ell_i\rho_{\pi_i}(Q)$. If $A(Q)\le b\,c(Q)$ for each
$Q\in\cc$ and $b\ge0$, then multiplying the partition rows by $\ell_i$
and summing gives
\begin{equation}\label{eq:weak}
 \sum_i\ell_i\rho_{\pi_i}(T)\ \le\ \sum_{Q\in\cc}x_Q A(Q)
 \ \le\ b\sum_{Q\in\cc}x_Qc(Q).
\end{equation}
This holds for every feasible vector. We will exhibit the partitions at
the final state of the search. The argument concerns the hypergraphic
relaxation. We make no corresponding claim for the bidirected cut
relaxation \cite{PT}.

\nextpage{Records and the search}
\section{Searching over records}\label{sec:search}

Remove unmentioned isolated vertices and test whether all terminals
are connected. In the rest of the proof the instance is feasible and
$s=|T|-1\ge1$. Fix
\begin{equation}\label{eq:constants}
 H_\ast=10^6,\quad M=2^{H_\ast+1},\quad
 \eta=10^{-6},\quad\gamma=1306/10^6,\quad \alpha=\ln 4-\gamma .
\end{equation}
A component of height at most $H_\ast$ will fit in $M$ positions.
We enumerate a larger class of tables on these positions. Some
describe trees and others just certify how links can be routed.
Their only role is to define a finite menu. Searching the menu lets us
reuse parts of an old purchase without reconstructing its history.

\subsection{Templates and physical realization}
Use a fixed alphabet of $M$ symbols, with separate tables for node
names, link IDs, row IDs and rebate sites. The same symbol may occur in
different tables. A template specifies the following data.
\begin{itemize}
\item A subset of the node names serves as the set of terminal ports. Each live link ID
has an ordered pair of ports as its endpoints. Their order records
the roles of the two ends in a move. Connectivity always ignores the order.
\item A row $e$ has two node names as physical ends and a bit at every
node name. A link \emph{uses} $e$ if the bits at its two ports differ.
Write $U_e$ for its set of live users and $t_e=|U_e|$.
\item A \emph{site} identifies a small group of links, a region of rows
and the data for one rebate. Different sites have disjoint regions.
Section~\ref{sec:trade} specifies the fields and tests.
\end{itemize}
For every pair of ports require that the physical ends of the rows
separating them form a subgraph in which those ports are connected.
One graph scan per port pair suffices. The row bits need not describe
cuts of the input graph.

Assign each node name to a vertex of $G$, with ports assigned to
terminals. The assignment need not be injective. Require every row's
ends to be mutually reachable, and distinct live IDs in the record to
give distinct ordered terminal pairs. Realize each row by a fixed
shortest path between its assigned ends, allowing the empty path.
Write $c_e$ for this distance when $e$ denotes a row. Different rows
may use the same input edge.

\lead{The menu}
For each legal template and assignment, keep only the record
\[
  (S_i,F_i,P_i,B_i),\qquad
  B_i=\sum_{e:t_e>0}c_e,\qquad
  P_i=\sum_e c_eH_{t_e}-\sum_{v} f_v .
\]
Here $S_i$ is the set of ordered terminal pairs, $F_i$ is the union of
the original edge IDs on all used rows, and $f_v\ge0$ is the rebate
of site $v$. All quantities are exact. The menu is the set of these
records, with identical tuples identified. Every link has its ends
connected in $F_i$, and $c(F_i)\le B_i$. A record can have no live
links, in which case it has no active site and zero bill and potential.

A binary tree gives a useful example of a template. Use an occurrence
name for every node, a row for each edge, and the descendants of its
lower endpoint for the one bits. The rows separating two leaves are
exactly their path. In a later state the leaf links may have changed,
but this test for routing them has not. This is why we can check the
physical ends once for all choices of links.

\nextpage{Two properties of the menu}
\subsection{The algorithm}\label{sec:algorithm}

A state is a subset of the menu. Its pair sets must be disjoint and their
union $S$ must connect $T$ with exactly $s$ links. Thus $S$ is a tree even
if we regard opposite orders as parallel edges. A loop or two parallel
edges would violate the count. Write $P=\sum_i P_i$, $B=\sum_i B_i$ and
$F=\bigcup_i F_i$. Then $F$ connects $T$ and $c(F)\le B$. We will
prove that $P_i\ge B_i$ for each record.

\begin{enumerate}
\item Construct a minimum spanning tree of the terminal distance graph
by Kruskal's algorithm \cite{Kruskal}. Store one separate record for
each selected pair, with one separating row of that length and no
rebate sites. This is the terminal metric initialization of
\cite{KMB}. Doubling and traversing any optimal tree and shortcutting
between successive terminals gives $P=B\le 2\,\OPT$ initially.
\item In each round, delete at most $M$ records and add at most $M+1$
records from the menu, in all possible ways. Keep only states passing
the tree test. Include the unchanged state. Choose one minimizing $P$
with fixed tie breaking. Move only if the decrease is strictly greater
than
\begin{equation}\label{eq:threshold}
 \tau=\eta B/s
\end{equation}
computed in the current state. Run $2\cdot10^6s$ rounds.
\item Scan $F$ to obtain a spanning forest and discard any edge that
can be removed while preserving terminal connectivity. A single pass
suffices since an indispensable edge stays indispensable under further
deletions. Return the surviving original IDs.
\end{enumerate}

At every step $P\ge B\ge\OPT$. A failed improvement test leaves a
state fixed forever. If $\OPT>0$, changing state in every round would
decrease $P$ by more than $2\,\OPT$. If $\OPT=0$ the initial potential
is already zero. Hence the output comes from a state where no neighbor
improves by more than $\tau$. Pruning leaves no extraneous component.
Section~\ref{sec:time} specifies the bit implementation.

\subsection{What the menu must guarantee}
A \emph{comparison tree} is a rooted full binary tree with distinct
terminal labels at the leaves. Every node has a position in $G$,
with the leaf positions given by the labels. Internal positions may
repeat. Each edge represents a walk between the positions of its ends.
Its length is the walk cost, counting repetitions. This allows
concatenation. Height counts edges from the root. The cost $c(K)$ of
such a tree is the sum of its edge lengths.

\begin{lemma}[Insertion]\label{lem:insert}
Every comparison tree $K$ of height at most $H_\ast$ with at least two
leaves admits a menu record $J$ whose links form a tree on exactly
those leaves and whose potential is at most $\alpha c(K)$.
\end{lemma}

\noindent
The second property must price every request with the same prices.
In unions used for analysis we give all links distinct IDs, even when
a new pair has already appeared.

\begin{lemma}[Exchange]\label{lem:exchange}
For each state there are real, possibly signed, prices $\ph_i$ on the
links $i$ of $S$, with $\ph(S)\ge B$. Let $J$ be any menu record forming
a tree on a subset of $T$ with at least two vertices. For every
$D\subseteq S$ for which $(S\setminus D)\cup J$ is a tree on $T$,
some neighbor has potential at most
\begin{equation}\label{eq:promise}
 P-\ph(D)+P(J),\qquad \ph(D)=\sum_{i\in D}\ph_i .
\end{equation}
\end{lemma}

\nextpage{From local prices to partitions}
\noindent
Here $J$ also denotes its fresh link set, and $P(J)$ its record
potential. The neighbor may change which old links survive.
The quantifier order matters. At the stopping state, \emph{one} price
vector satisfies, for all the indicated $J,D$,
\begin{equation}\label{eq:stop}
                    \ph(D)\le P(J)+\tau .
\end{equation}

\section{A partition bound from signed prices}\markright{Signed prices}\label{sec:fit}
Set $p_i=\max\{\ph_i-\tau,0\}$. Let $0<\theta_1<\cdots<\theta_b$
be their distinct positive values and put $\theta_0=0$.
For $\pi_j$ take the components of the links of price $p_i<\theta_j$
on $T$, with $\ell_j=\theta_j-\theta_{j-1}$. Because $S$ is a tree,
\begin{equation}\label{eq:layer}
  \sum_j\ell_j\rho_{\pi_j}(T)=\sum_{i\in S}p_i
  \ge\ph(S)-s\tau\ge(1-\eta)B.
\end{equation}
Empty sums cause no problem. We bound $A(Q)$ of~\eqref{eq:weak}
on each column. The shift makes it essential to control the requested
set at price zero.

\begin{lemma}\label{lem:rep}
For the leaf set $Q$ of a comparison tree $K$ of height at most
$H_\ast$, one has $A(Q)\le\alpha c(K)$.
\end{lemma}
\begin{proof}
In each component of the zero-price links that meets $Q$, retain one
representative in $Q$. Every $\pi_j$ coarsens this partition, so all
ranks of $Q$ are preserved. With fewer than two representatives the
claim follows. Otherwise prune $K$ to the representatives and
suppress unary vertices, concatenating their walks. Take $J$ from
Lemma~\ref{lem:insert} on this tree.

Start with all links of $J$ and scan $S$ by increasing $p_i$, taking
links joining different components. Every zero-price link can be kept,
since contracting the zero-price forest leaves the representatives
distinct. At level $j$, the light old forest alone has $|\pi_j|$
components. Adding $J$ merges exactly the blocks it meets, decreasing
that count by $\rho_{\pi_j}(Q)$. The scan preserves the components of all
links seen so far. Thus it will still take $|\pi_j|-1-\rho_{\pi_j}(Q)$
old links at or above $\theta_j$, out of $|\pi_j|-1$ available there.

This argument also explains the use of representatives. Without
pruning, two terminals joined by zero-price links could be
connected by $J$, forcing a rejection with $\ph_i<\tau$.
Such a link would not pay the shift subtracted from its price.

Let $D$ consist of the old links rejected by the scan. Summing their
counts at each level against $\ell_j$, and using $|D|=|J|\ge1$, gives
\[
 A(Q)=\sum_{i\in D}p_i=\ph(D)-|D|\tau
 \le P(J)+(1-|D|)\tau\le\alpha c(K).
\]
The second equality holds because every rejected link has positive
price. The first inequality is~\eqref{eq:stop}. In particular $D$ supplies
enough copies of the shift to pay the stopping tolerance, even for
a comparison involving only two representatives.
\end{proof}

\nextpage{Cutting comparison trees}
\subsection{Removing the height restriction}\label{sec:height}
The bounded-component reduction of Borchers and Du \cite{BD} controls
the cost of restricting component size. We prove the height version
needed here, following the depth decomposition in \cite{SF}. The choice
of pieces must work for all partition rows.

\begin{lemma}\label{lem:bands}
For every $Q\in\cc$ and integer $h\ge1$ there are comparison trees
$K_i$ of height at most $h$, with leaf sets $Q_i\subseteq Q$, satisfying
\[
  \sum_i c(K_i)\le (1+1/h)c(Q),\qquad
  \rho_\pi(Q)\le\sum_i\rho_\pi(Q_i)\quad\text{for every }\pi .
\]
\end{lemma}
\begin{proof}
Take a cheapest tree for $Q$, remove leaves outside $Q$, and root it.
For an internal required vertex use a new leaf at the same position
with a zero-length edge. Replace high degrees by binary branching at
the same position. Suppress unary vertices, discarding any unary stem
at the root. We obtain a comparison tree with one leaf per member of
$Q$, at no additional cost.

For each node $v$, write $n_v,m_v$ for the shortest and longest
distances to descendant leaves. For children $u,w$ reached by edges
of lengths $a,b$,
\[
  n_v+m_v\le a+m_u+b+m_w .
\]
Indeed the maximum of the two far distances is $m_v$ and their
minimum is at least $n_v$. Summing cancels all nonroot far distances.
As the leaf distances are zero, this gives
\[
 \sum_v n_v+m_{\rm root}\le c(Q),\qquad
 \sum_{v\ne{\rm root}} n_v\le c(Q).
\]
The second sum bounds the total charge for trying every cut residue.

Choose a residue modulo $h$ and cut at every positive depth in this
residue. At a cut node $v$ start a new piece. In the piece above,
replace the incoming edge by that edge followed by a path of length
$n_v$ to a closest descendant leaf. Use the same closest leaf
recursively, breaking ties by a fixed order on leaves. Thus the
chosen leaf also occurs in the piece below. If another cut intervenes
on its path, the same leaf is closest with the same tie rule there.
Within one piece, extensions are into disjoint subtrees. No label
repeats, and the replacing path counts as just one edge. Cuts at
leaves may create singletons of cost and rank zero.

The cost added by a residue is the sum of its cut distances $n_v$.
Some residue adds at most $c(Q)/h$. For any partition, the rank of
a union of two sets sharing a leaf is at most the sum of their ranks.
Joining the pieces from the bottom up proves the second inequality
for the same residue.
\end{proof}

\lead{Closing the comparison}
By Lemmas~\ref{lem:rep} and~\ref{lem:bands} with $h=H_\ast$ we have
$A(Q)\le\alpha(1+1/H_\ast)c(Q)$ for every $Q$. Consequently
\[
 (1-\eta)C\le(1-\eta)B\le\sum_j\ell_j\rho_{\pi_j}(T)
 \le \alpha(1+1/H_\ast)L
\]
by~\eqref{eq:layer} and~\eqref{eq:weak}. This proves~\eqref{eq:main}
once the two menu lemmas, $P\ge B$ and the numerical bound are established.

\nextpage{The four distinguished links}
\section{Paying a request by changing old links}\markright{Changing old links}\label{sec:trade}

Here we specify the rebate sites in a template. A site reserves
four distinct link IDs, called its \emph{keys}. Their ordered ends are
\[
  \lkA=yz,\qquad \lkB=oy,\qquad \lkC=yx,\qquad \lkE=zu .
\]
The first three must be live. The last may be absent, with its ID
reserved but unused and $u$ ignored. Keys of distinct sites are
disjoint. In a state, live keys at one site form a subtree of the
terminal tree. Thus the displayed ports map to distinct terminals,
omitting $u$ if absent.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 pt/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5.4mm,font=\small},
 branch/.style={draw=ink,line width=.92pt},slot/.style={font=\small,fill=white,inner sep=1.4pt,text=sea},
 keylabel/.style={font=\small,fill=white,inner sep=1.6pt,text=rust},
 tag/.style={font=\small\itshape,text=ink}]
\node[tag] at (2.7,3.47) {Row classes};
\node[tag] at (10.15,3.47) {Keys in the terminal tree};
\coordinate (v) at (2.7,2.85);
\coordinate (l) at (1.18,1.76);
\coordinate (r) at (4.22,1.76);
\draw[branch] (l) --node[slot]{$p$} (v) --node[slot]{$q$} (r);
\foreach \w in {v,l,r} \fill[ink] (\w) circle (2.1pt);
\foreach \t/\px/\top/\labelx in {x/0/l/X,y/1.8/l/L,z/3.6/r/R,u/5.4/r/U}{
 \draw[branch] (\top)--node[slot]{$\arm{\labelx}$}(\px,.4);
 \node[pt] at (\px,.4) {$\t$};}
\node[above right,inner sep=3pt] at (v) {$v$};
\draw[slate!50] (6.55,.18)--(6.55,3.05);
\coordinate (X) at (7.38,.4);
\coordinate (Y) at (9.22,.4);
\coordinate (Z) at (11.06,.4);
\coordinate (U) at (12.9,.4);
\coordinate (O) at (9.22,2.65);
\draw[branch] (X) --node[keylabel]{$\lkC$} (Y) --node[keylabel]{$\lkA$} (Z) --node[keylabel]{$\lkE$} (U);
\draw[branch] (O) --node[keylabel]{$\lkB$} (Y);
\foreach \t/\w in {x/X,y/Y,z/Z,u/U,o/O} \node[pt] at (\w) {$\t$};
\end{tikzpicture}
\end{center}
\figtext{fig:fork}{Each sloping arm may represent a chain of physical
rows. For example, the $\arm L$ rows separate $y$ from the other
named ports and have three key users. An incoming link $\lkB$ may
also use rows outside the site.}

A site owns a region of rows, disjoint from all other regions.
Classify its rows by the following table. The bit column specifies
\emph{exactly} the named ports with bit one, including the convention
that the bit at $o$ is zero. Other ports are unrestricted.
\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
Class&Bit one&Key users&Other users\\
\midrule
$p$ & $y,x$ & $\lkA,\lkB$ & none\\
$q$ & $z,u$ & $\lkA$ & none\\
$\arm L$ & $y$ & $\lkA,\lkB,\lkC$ & allowed\\
$\arm R$ & $z$ & $\lkA,\lkE$ & allowed\\
$\arm X$ & $x$ & $\lkC$ & allowed\\
$\arm U$ & $u$ & $\lkE$ & allowed\\
\bottomrule
\end{tabular}
\end{center}
If $\lkE$ is absent there are no $\arm R,\arm U$ rows.
Outside the region, no row may separate the ends of a live
$\lkA,\lkC$ or $\lkE$. The table gives tests on bits, so even a
template without an underlying binary tree is well defined.

Finally choose an integer $3\le d\le9$ and a set $G_v$ of at most
$d-3$ guards. Each guard must use some row in the region. Give each
regional row a fixed integer floor $1\le m_e\le4$, no larger than the
number of current users in the union of keys and guards. These data
complete the structural tests. A guard can be shared. A key also
listed as a guard is charged in both capacities.

\nextpage{Rebates and bids}
\subsection{The rebate}
In a site let $p,q$ also denote the total cost of the two head classes.
For $Y\in\{L,R,X,U\}$ put $Y_0=\sum_{e\in\arm Y}c_e/t_e$. Use
$Y_1=\sum_{e\in\arm Y}c_e/(t_e-1)$ for $Y=L,R$ and
$Y_\ast=\sum_{e\in\arm Y}c_e/m_e$ for $Y=X,U$.
Thus $X_\ast\ge X_0$ and $U_\ast\ge U_0$ even after some users leave,
provided the floor is still covered.

Only $\arm R$ rows carry a tax. Put $z(t)=1/\max(3,t)$.
For $t\le3$ set $\tax_d(t)=\delta_d(t)=0$. For $t\ge4$ set
\begin{equation}\label{eq:tax}
 \delta_d(t)=\frac{\tax_d(t-1)+1/[t(t-1)]}{d+t-2},\qquad
 \tax_d(t)=(t-2)\delta_d(t).
\end{equation}
Write $Z=\sum_{\arm R} c_e z(t_e)$ and
$\tc=\sum_{\arm R}c_e\tax_d(t_e)$. The following quantities are in
units of cost.
\begin{align*}
 a&=p/2+q,& g&=L_1-L_0,& g_R&=R_1-R_0,\\
 \sigma&=(p-q)/2+L_1-Z,&
 \Gamma_X&=a+R_1-X_\ast,&\Gamma_U&=a+L_1-U_\ast,\\
 \Gamma_A&=g+R_1-U_\ast,&
 \Gamma_X^\circ&=a+R_1-X_0,&\Gamma_U^\circ&=a+L_1-U_0 .
\end{align*}
A circle indicates use of the current load instead of the floor.
The \emph{rebate} subtracted from the potential is
\begin{equation}\label{eq:rebate}
 f=\left[\min\left\{
 \frac{g-\tc}{d},\
 \frac{\sigma-\tc}{d+1},\
 \frac{\Gamma_X-\tc}{d},\
 \frac{\Gamma_U+g_R-\tc}{d},\
 \frac{\max(\Gamma_U,\Gamma_A)-\tc}{d}
 \right\}\right]_+ .
\end{equation}
Here $[z]_+=\max(0,z)$. Each term protects a different response to a
deletion. The maximum permits either of two ways to pay for losing
$\lkA$. The tax reserves funds for changes in the rebate itself.

\begin{lemma}\label{lem:bill}
Every menu record satisfies $P_i\ge B_i$.
\end{lemma}
\begin{proof}
All taxes are nonnegative, so $0\le f\le g/d$. An $\arm L$ row has
$t_e\ge3$. Its contribution to $g/d$ is at most
$c_e/[3t_e(t_e-1)]\le c_e(H_{t_e}-1)$. Regions are disjoint. The
harmonic potential of every other used row covers at least its cost.
\end{proof}

\subsection{Prices fixed before the request}
Start each live link $i$ at $w_i=\sum_{e:i\in U_e} c_e/t_e$, so the
initial sum is $B$. For each site with $f>0$, set
\begin{equation}\label{eq:split}
 b=(d+1)f+\tc,\qquad b_C=\max(0,\min(b,\Gamma_U^\circ+f)),\qquad b_A=b-b_C .
\end{equation}
Add $b_A,b_C$ to $\lkA,\lkC$, respectively. Subtract $f$ for every live
key and again for every guard. On each $\arm R$ row subtract
$c_e\delta_d(t_e)$ from each nonkey user. Add all adjustments to obtain
$\ph_i$. No adjustment comes from a zero-rebate site.

There are at most $4+(d-3)=d+1$ deductions of $f$, counting
multiplicities. Each $\arm R$ row has precisely $t_e-2$ nonkey users,
so its total deduction is $c_e\tax_d(t_e)$. The two additions sum
to $b$. It follows that
\begin{equation}\label{eq:total}
                            \ph(S)\ge B .
\end{equation}
These prices need not be stored. For each projected record fix one
legal realization, once for the entire pricing argument. We use its
internal IDs, prefixed by the record name. All later requests are
priced using these same realizations.

\nextpage{Simultaneous retirements}
\subsection{Losing users without losing the keys}\label{sec:batch}
Call the links in a request $D$ the requested retirements. We first
compute what is owed by a site, leaving the question of realizing all
endpoint changes in one tree to Section~\ref{sec:global}.
For a row of initial load $t$, let $j$ be the number of its users
in $D$ and $u$ its final load. Per unit cost the drop of the harmonic
term in excess of the basic prices is
\begin{equation}\label{eq:residual}
                    H_t-H_u-j/t .
\end{equation}
For unchanged unused rows take this as zero. Directly retiring the
requested users gives $u=t-j$ and a nonnegative excess.

Close a site if any key or guard is requested, even if a later repair
restores a link. Otherwise keep the site and recompute its rebate using
the new loads. If no key is requested the local action is direct
retirement. We will verify that the other sites leave exactly these
user sets in this region. If a guard is requested, the loss of $f$ on
closing is covered by its deduction in the price. If $f=0$, direct
retirement suffices whether or not the site remains active.

\begin{lemma}\label{lem:tax}
If no key or guard is requested, any decrease in $f$ is at most the
sum of the tax deductions on the requested users and the harmonic
excess~\eqref{eq:residual} in the region, with row costs included.
\end{lemma}
\begin{proof}
It suffices to consider $f>0$. A right row drops from $t$ to $u\ge2$.
For $i\ge3$ the recurrence~\eqref{eq:tax} gives
\[
 z(i-1)-z(i)+\tax_d(i-1)-\tax_d(i)=d\,\delta_d(i).
\]
For $i=3$ both sides vanish. Inductively $0\le\delta_d(i)\le
1/[i(i+1)]$. Indeed, for $i\ge4$ the numerator in~\eqref{eq:tax}
is at most $(i-2)/[i(i-1)]$, and $d+i-2\ge i+1$.
For $i<t$ this implies $\delta_d(i)-\delta_d(t)\le1/i-1/t$.
Summing, including $i=t$ with equality, gives
\[
 \sum_{i=u+1}^t \delta_d(i)
 \le (t-u)\delta_d(t)+H_t-H_u-(t-u)/t .
\]
The first term on the right is exactly the tax deducted on the
retirements per unit cost.

Let $R'$ denote the sum of these right-hand sides times row costs.
The increase in $Z+\tc$ is at most $d R'$ by the telescoping identity.
Since $Z$ cannot decrease, the same upper bound holds for the increase
in $\tc$. The two heads stay fixed. Both floors on the side arms are
preserved, and $L_1,R_1,g,g_R$ cannot decrease. Thus each affine term
in~\eqref{eq:rebate}, including both alternatives of the last term,
can decrease by at most $R'$. The minimum, maximum and positive part
preserve that one-sided bound. The other rows have nonnegative excess.
\end{proof}

\markright{Key retirements}
\subsection{Which link may change?}\label{sec:response}

Suppose $f>0$ and a nonempty set $D_0$ of live keys is requested.
The site closes. By~\eqref{eq:split}, after allowing for the lost
rebate and the deductions on the requested keys, it suffices to earn
the following amount beyond the basic prices.
\begin{equation}\label{eq:need}
  \one_{\lkA\in D_0}b_A+\one_{\lkC\in D_0}b_C-(|D_0|-1)f .
\end{equation}
Dropping the guard and tax deductions can only increase this
obligation. From~\eqref{eq:rebate} we have
\begin{equation}\label{eq:live}
 b\le \sigma,\qquad
 b-f\le\min\big\{g,\Gamma_X,\Gamma_U+g_R,\max(\Gamma_U,\Gamma_A)\big\}.
\end{equation}

The following table specifies changes to direct retirement. Restoring
a key means undoing its requested retirement. The right column gives
a lower bound on the available harmonic excess, proved in Section~\ref{sec:excess}. In a row with two alternatives either one must suffice.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}L{.247\linewidth}Yl@{}}
\toprule
Requested keys&Action&Excess at least\\
\midrule
At least two of $\lkA,\lkB,\lkC$ & No change & $g$\\[2pt]
$\lkC$ only & Move $\lkB$ from $oy$ to $oz$ & $\sigma$\\[2pt]
$\lkC,\lkE$ only & Retire $\lkA$, restore $\lkC$ & $\Gamma_X^\circ$\\
 & or retire $\lkA$, restore $\lkE$ & $\Gamma_U^\circ$\\[2pt]
$\lkA,\lkE$ only & No change & $g_R$\\[2pt]
$\lkA$ only & Retain the ID of $\lkE$ as $yz$ & $U_0-a-L_0$\\
 & or retain that ID as $yu$ & $R_1-a-L_0$\\[2pt]
Neither $\lkA$ nor $\lkC$ & No change & $0$\\
\bottomrule
\end{tabularx}
\end{center}
For the two-alternative rows, do nothing beyond direct retirement if
$b_C=0$ in the $\lkC,\lkE$ row or $b_A=0$ in the $\lkA$ row.
The required excess is then nonpositive.

\lead{Checking the promises}
For the first row, \eqref{eq:need} is at most $b-f\le g$. For $\lkC$
alone we have $b_C\le b\le\sigma$. For $\lkC,\lkE$ with $b_C>0$,
$b_C-f\le b-f\le\Gamma_X\le\Gamma_X^\circ$ and
$b_C-f\le\Gamma_U^\circ$ by the split.

If $b_A>0$, then $b_C<b$ and $\Gamma_U^\circ+f\le b_C$. Hence
$\Gamma_U\le\Gamma_U^\circ<b-f$ and $b-f\le\Gamma_A$. It follows that
\[
 b_A\le b-f-\Gamma_U^\circ\le
 \min\{g,\Gamma_A,\Gamma_U+g_R\}-\Gamma_U^\circ .
\]
The three terms after subtraction are respectively $U_0-a-L_0$,
at most $R_1-a-L_0$, and at most $g_R$. This pays for both rows
involving $\lkA$ that remain to check. Moreover $U_0>0$ forces
$\lkE$ to exist, so its ID is available in the single-retirement case.
This explains why the last constraint in~\eqref{eq:rebate} uses a maximum.

\markright{Physical accounting}
\subsection{Verifying the excess, row by row}\label{sec:excess}

For a row of positive load, write $\Delta=t-u-j$. This is the
additional net number of users lost beyond the request. Only one
extra user can be added to any row by the responses. Whenever
$u\le t+1$,
\begin{equation}\label{eq:gain}
 H_t-H_u-j/t\ \ge\ \Delta/t+
 \begin{cases}
  1/(t-1)-1/t,& t-u\ge2,\\
  0,& t-u<2 .
 \end{cases}
\end{equation}
For $u\le t$ this follows by keeping the second decrement separately.
For $u=t+1$ use $-1/(t+1)\ge-1/t$.

The table gives $\Delta$ for each changed response, relative to the
\emph{original} request. A superscript $+$ means at least two users
are actually lost. Entries follow by counting separated pairs in
Figure~\ref{fig:fork} and the bit table. Retirements of nonkeys
are included in $j$ as well as in $t-u$.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Response & $p$ & $q$ & $\arm L$ & $\arm R$ & $\arm X$ & $\arm U$\\
\midrule
$oy\to oz$ & $1$ & $-1$ & $1^{+}$ & $-1$ & $0$ & $0$\\
Restore $\lkC$ & $1$ & $1$ & $0$ & $1^{+}$ & $-1$ & $0$\\
Restore $\lkE$ & $1$ & $1$ & $1^{+}$ & $0$ & $0$ & $-1$\\
$\lkE\to yz$ & $-1$ & $-1$ & $-1$ & $0$ & $0$ & $1$\\
$\lkE\to yu$ & $-1$ & $-1$ & $-1$ & $1^{+}$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

For the first response the two heads contribute exactly $(p-q)/2$.
On $\arm L$, inequality~\eqref{eq:gain} yields $1/(t-1)$ per unit
cost. On $\arm R$ it yields at least $-1/t$ for $t\ge3$. When $t=2$
the two users are the retained keys $\lkA,\lkE$, so the load rises
from two to three and the exact loss is $1/3$. These bounds give
$\sigma$.

For the two restorations the heads contribute $a=p/2+q$.
The right or left arm with the second decrement contributes at least
$R_1$ or $L_1$. Keeping the side user that would have retired costs
at most $X_0$ or $U_0$ respectively. For the last two responses the
heads contribute $-a$, the left arm contributes at least $-L_0$,
and the saving comes from $\arm U$ or $\arm R$ as indicated.

With direct retirement $\Delta=0$. Losing at least two of
$\lkA,\lkB,\lkC$ earns at least $g$ on $\arm L$. Losing $\lkA,\lkE$
earns at least $g_R$ on $\arm R$. These arguments prove every
entry in the response table even with arbitrary simultaneous nonkey
retirements. It remains to justify two points. The chosen responses
must fit together in a tree, and on every row the nonkey changes must
indeed coincide with the original request.

\markright{One simultaneous exchange}
\subsection{Making all changes in one tree}\label{sec:global}

\noindent\textit{Proof of Lemma~\ref{lem:exchange}.}\enspace
Use the prices of Section~\ref{sec:trade}, fixed from one realization
per record. Equation~\eqref{eq:total} proves the sum bound. Starting
with the tree $(S\setminus D)\cup J$, perform the following three
stages. Every decision about which instruction to issue is based on
$D$. Only the choice between two permitted outcomes is deferred.

\lead{1. Restore one of two requested keys}
Process all sites requesting the $\lkC,\lkE$ exchange, in any order.
Throughout this stage the tree is a subset of the original old links
together with the whole connected $J$. Remove $\lkA$. If neither
$\lkC$ nor $\lkE$ crosses the resulting cut, then $y,x$ lie on one
side and $z,u$ on the other. The path from $y$ to $x$ on its side
must contain a link of $J$. Otherwise it would be a path in the old
tree $S$ avoiding its unique $yx$ link, which is absent. The same
argument applies to $z,u$. This would put links of the connected $J$
on both sides with no link between them, a contradiction. Restore
a crossing key. The invariant holds for the next site.

\lead{2. Retarget a surviving key}
Now handle each single-$\lkA$ request with $b_A>0$. Its $\lkE=zu$
still survives, by disjointness of keys. Remove $\lkE$ from the
current tree. The vertex $y$ lies on one side of the cut, so $yz$ or
$yu$ crosses. Give $\lkE$ that pair of endpoints. This stage can
create new old-record pairs. It uses only the current cut and no
longer needs the old-subset invariant.

\lead{3. Slide an incoming end}
For each single-$\lkC$ instruction replace $oy$ by $oz$. The link
$yz$ used for the slide is still present. Deleting $oy$ puts $y,z$
on the same side, so $oz$ reconnects the tree. No stage changes $J$.

\lead{Compatibility across regions}
Off its own region, the two ends of each live $\lkA,\lkC,\lkE$ agree
in every row bit. This also holds for a replacement $yu$, by the
equalities for $yz$ and $zu$. Restorations and retargetings therefore
change no user there. Moving $\lkB$ from $oy$ to $oz$ leaves its bit
test unchanged there. It follows that on each row every user other
than that site's keys behaves exactly as in the request. Outside all
regions, this holds for every user.

Consequently a surviving site preserves its named keys and their bits,
and every guard remains a user of a regional row. All its floors
remain covered. Deactivation changes no other site's reserve of IDs.
Thus the local user calculations apply simultaneously.
For example, a guard may be the incoming key of another site. If that
key slides, its membership in the guarded rows is preserved by the
off-region bit equality. A key restored or retargeted in the first two
stages cannot be such a guard, since it did not use a row there.

\nextpage{Two possible outcomes}
\subsection{Returning to the actual neighborhood}

\noindent
\textit{Conclusion of the exchange proof.}\enspace
A region of a surviving site pays its share by Lemma~\ref{lem:tax}.
A closed site pays its loss and its net bid adjustment by
\eqref{eq:need} and the response bounds, or by a guard deduction if
only a guard was requested. All remaining rows pay the basic prices.
Thus the sum of potentials of the old records drops by at least
$\ph(D)$. Adding $J$ costs $P(J)$.

Modify endpoints at the ports in the fixed realizations and then take
their images. All replacement ends are named ports, so the original
routing condition still applies. The resulting terminal tree cannot
have repeated nonempty pairs or loops. Thus each record passes the
injectivity test, and the nonempty pair sets are disjoint across
records. If some empty records project to identical tuples, identifying
them cannot increase potential. Unrequested records are unchanged.
The number of touched records is at most $|D|=|J|\le M$. Replacing
them by their successors and adding $J$ is a tested neighbor. This
gives~\eqref{eq:promise} for the projected search.\hfill\qedsymbol

\subsection{Why both reconnections are needed}
Consider Figure~\ref{fig:fork} with one row per class, no nonkey users
in the region, all floors one, no guards and $d=3$. In the order
$p,q,\arm L,\arm R,\arm X,\arm U$, take row costs $(2,0,6,6,1,5)$.
Use the depicted tree as the row network, adding a unit edge
from $o$ to $v$ outside the region. Take the five ports as terminals.
Here $a=1$, $g=1$, $g_R=3$, $\sigma=2$, $\Gamma_X=6$,
$\Gamma_U=-1$, $\Gamma_A=2$ and $\tc=0$. Thus $f=1/3$,
$b_C=0$ and $b_A=4/3$. The price promised for $\lkA$ is
$6+4/3-1/3=7$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 nodept/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5.4mm,font=\small},
 retained/.style={ink,line width=1pt},
 newlink/.style={sea,line width=1.5pt,densely dashed},
 replace/.style={rust,line width=1.5pt},
 tag/.style={font=\small\itshape,text=ink}]
 \foreach \s/\j/\a in {0/u/z,7.2/z/u}{
  \begin{scope}[shift={(\s,0)}]
  \coordinate (x) at (0,0);\coordinate (y) at (1.55,0);
  \coordinate (o) at (1.55,1.02);\coordinate (z) at (3.48,1.02);\coordinate (u) at (3.48,0);
  \draw[retained] (x)--(y)--(o);
  \draw[newlink] (y)--(\j);
  \draw[replace] (y)--(\a);
  \foreach \k in {x,y,o,z,u} \node[nodept] at (\k) {$\k$};
  \node[tag] at (1.89,1.74) {Insert $y\j$, retarget $\lkE$ to $y\a$};
  \end{scope}}
 \draw[slate!50] (5.48,-.27)--(5.48,1.91);
\end{tikzpicture}
\end{center}
\figtext{fig:pivot}{Both requests retire $\lkA=yz$. Dashed links belong
to the insertion. The heavy solid link from $y$ to the right
carries the old ID $\lkE$ after the cut test. Thin solid links
are unchanged.}
\noindent
On the left, after removing $zu$ the new link $yu$ leaves $z$
isolated. On the right, the new $yz$ leaves $u$ isolated. Thus the two
cases force different outcomes of the cut test. We can check both
against the same initial bid by counting users in the old record.
The last column gives the harmonic charge inside the region, before
any rebate.
\begin{center}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lccccccr@{}}
\toprule
Old record & $p$ & $q$ & $\arm L$ & $\arm R$ & $\arm X$ & $\arm U$ & Charge\\
\midrule
Before the request & 2 & 1 & 3 & 2 & 1 & 1 & 29\\
Retarget $\lkE$ to $yz$ & 2 & 1 & 3 & 1 & 1 & 0 & 21\\
Retarget $\lkE$ to $yu$ & 2 & 1 & 3 & 0 & 1 & 1 & 20\\
\bottomrule
\end{tabular*}
\end{center}
On the left the old record effectively loses $zu$, saving
$R_0+U_0=8$. On the right it loses both uses of the right arm,
saving $6H_2=9$. Each saving pays the lost $1/3$ rebate and the bid
of $7$. The new record has its own charge in~\eqref{eq:promise}.
Using just $\Gamma_U$ in place of the final maximum in
\eqref{eq:rebate} would have erased the rebate in this example.

\nextpage{The cost of a binary fork}
\section{Improving the harmonic bound}\label{sec:binary}

Consider a comparison tree of any height. Give each node its own
name, even if several nodes occupy the same input vertex. Use the
tree rows of Section~\ref{sec:search} with lengths repriced at shortest
path distances. This cannot increase the comparison cost. For the
insertion proof allow arbitrary nonnegative real row lengths
and as many occurrence names as there are nodes. We impose the size
bound when placing the result in the menu.

\subsection{Ordinary links and a star}
At every fork choose a preferred child. Following preferred children to
a leaf gives the \emph{anchor}. Each fork owns a link joining the anchors
of its two children, preferred end first. These links form a tree on
the leaves, by induction. An ordinary fork receiving $k$ external links
ending at its anchor sends $k+1$ to the preferred child and one to the
other. At the root $k=0$.

At a fork $v$, fix the preferred paths starting at its grandchildren.
Together with the two child edges they form a \emph{window}.
The latter edges are the heads at relative depth one. Each arm starts
with a grandchild edge at relative depth two and continues down the
frozen path. A missing pair of arms is empty. Orient the two levels
as in Figure~\ref{fig:fork}, with $y$ on the preferred arm of the
preferred child and $z$ on the preferred arm of the other child.
Then $\lkA=yz$, and the child links, when present, are
$\lkC=yx$ and $\lkE=zu$.

Besides the ordinary orientation we can form a \emph{star} by changing
$zu$ to $yu$, retaining $yz$. This moves one end along a surviving
link, hence preserves the tree. The preferred head now has load
$k+2$ and the other head has load two. In particular \emph{both}
heads gain a user. The two links $yz,yu$ each enter one grandchild
subtree on the other side. Neither continues a second time along
the $z$ arm.

For a chosen arm $Y$ with lengths $y_h$ put
\[
 D_k(Y)=\sum_{h\ge2}y_h\big(H_{h+k}-H_{h-1}\big).
\]
Subtract a common baseline, load one on each head and $h-1$ on
each arm edge of depth $h$. With chosen arms $Y,Z'$ on the preferred
and other side, the relative costs are
\begin{align}
 O_k&=(H_{k+1}-1)p+D_k(Y)+D_0(Z'),\label{eq:ordinary}\\
 S_k&=(H_{k+2}-1)p+q/2+D_{k+1}(Y).\label{eq:star}
\end{align}
Indeed, the four ordinary arm loads, in the order
$\arm L,\arm R,\arm X,\arm U$, are $h+k,h,h-1,h-1$.
For the star they are $h+k+1,h-1,h-1,h-1$.
If $zu$ is absent, the two right arms vanish and the same-direction
ordinary cost is at most the formal star cost. It is safe to include
this star in a minimum.

\markright{A local inequality}
\subsection{Two gains and a uniform target}\label{sec:gain}
There are eight ordinary choices, counting duplicates for missing
arms, and four star costs. The ordinary mean $\overline O_k$ has
coefficient $(H_{k+1}-1)/2$ on each head and
\[
                 \frac1{2h}+\frac{H_{h+k}-H_h}{4}
\]
on each arm edge at depth $h$. This follows by averaging the two
possible roles of each side and the two choices within it.

When $k=1$ we allow an ordinary choice to receive the rebate
\eqref{eq:rebate}. For each $i,j\in\{0,1,2,3\}$ use
\begin{equation}\label{eq:locks}
 d=3+i+j,\qquad
 m_{\arm X,h}=\min(i+1,h-1),\quad m_{\arm U,h}=\min(j+1,h-1).
\end{equation}
All other floors are one. Evaluate with the ordinary loads above.
If the preferred child is a leaf then $g=0$ and the rebate is zero.
Section~\ref{sec:joint} will verify that the floors are supported by
actual guards and that the incoming link has the right orientation.

Let $K_k$ be $\overline O_k$ minus the least of all allowed relative
costs. We use $k=1,3$. For $k=1$ take the minimum over ordinary costs,
star costs and ordinary costs less any one of the 16 rebates for that
orientation. For $k=3$ take only ordinary and star costs. Hence
$K_k\ge0$. The gains depend on the window but are invariant under
reordering its two levels.

\begin{lemma}[Window inequality]\label{lem:window}
Set $r=218772100/10^9$ and $t=12491160/10^9$.
For each nonnegative window of arbitrary finite depth,
\begin{equation}\label{eq:window}
 r K_1 + t K_3 \ \ge\ \sum_{e\text{ in the window}} c_e b(h_e),
 \qquad b(h)=\frac{\beta_{\min(h,12)}}{10^9}-\frac{(h-12)_+}{156},
\end{equation}
where $h_e$ is relative depth and the signed integers $\beta$ are
\end{lemma}
\vspace{-4pt}
\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$h$&1&2&3&4&5&6\\
$\beta_h$&$-500$&$1686724$&$-32196$&$-451891$&$-675063$&$-952971$\\
\midrule
$h$&7&8&9&10&11&12\\
$\beta_h$&$-1253605$&$-1475381$&$-1677901$&$-2001858$&$-2185390$&$-2340674$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The positive coefficient at depth two is deliberate. Under a
fair orientation an edge is seen by all windows one or two levels
above it. Its chance of appearing farther up then halves at each level.
Consequently, the negative deep coefficients can be paid for by the
depth-two gain. The rates are chosen to satisfy $4r+10t=1$, which
will make the scheduling rule in Section~\ref{sec:joint} a probability
distribution.

\markright{Encoding the window inequality}
\subsection{The finite calculation}\label{sec:finite}
First suppose all depths are at most 12. Use a nonnegative vector $v$
of length 48. Its first 46 coordinates are the two heads, then four
arms per level in the fixed order $\arm L,\arm R,\arm X,\arm U$ at
levels $2,\ldots,12$. A coordinate contains the sum of all costs at
that position, zero if absent. The last two coordinates are
$K_1,K_3$. The desired inequality is $\zeta\cdot v\le0$, where the cost
entries of $\zeta$ are $\beta_h/10^9$ and its last entries are $-r,-t$.

Number the four arms $0,1,2,3$ in the fixed order.
For $n=4a_0+2a_1+a_2$ with $a_i\in\{0,1\}$, prefer side $a_0$,
choosing arms $a_0+2a_1$ and $1-a_0+2a_2$, in that order. The other two are
their partners on the respective sides. Write $D_{k,n}$ for
$\overline O_k-O_k$ in this orientation. Extend $D_{k,n}$ to
$n=8,\ldots,11$ by using $\overline O_k-S_k$ with preferred arm
$0,2,1,3$ respectively.
Relabel the two sides and their arms so that $D_{1,0}$ is largest
among the eight ordinary $D_{1,n}$. This merely permutes positions at
each depth and permutes the available choices for both gains.

All row numbers start at zero. An available row represents a linear
form known to be nonpositive at $v$.
\begin{center}
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Row&Linear form\\
\midrule
$n,\ 12+n$ for $0\le n<12$ & $D_{1,n}-K_1$ and $D_{3,n}-K_3$, respectively\\
$23+n$ for $1\le n\le7$ & $D_{1,n}-D_{1,0}$\\
$31+6a+m$ & $D_{1,n}-K_1+F_m(n,i,j)$ with $a=32i+8j+n$,
$0\le n<8$ and $0\le m<6$\\
$799$ & Zero, used for padding\\
\bottomrule
\end{tabularx}
\end{center}
For the specified ordinary choice and floors~\eqref{eq:locks},
$F_0,\ldots,F_3$ are the first four fractions in~\eqref{eq:rebate}.
The last two are $(\Gamma_U-\tc)/d$ and $(\Gamma_A-\tc)/d$.

Initially rows $0$ through $30$ and row $799$ are available.
For each $0\le a<128$ at least one of the following five alternatives
is valid. With $j_0=31+6a$, we may add
\begin{equation}\label{eq:branches}
 \{j_0\},\quad\{j_0+1\},\quad\{j_0+2\},\quad
 \{j_0+3\},\quad\{j_0+4,j_0+5\}.
\end{equation}
Indeed $K_1\ge D_{1,n}+f$. Take any minimizer of the five terms before
the positive part. If the maximum is the minimizing term, \emph{both}
of its entries are at most $f$. This handles ties, zero prices and
negative minima. A proof tree may choose a different $a$ at each
node, provided it proves all five children. No region of the price
space is discarded.

\markright{An exact certificate}
\subsection{Checking the finite proof tree}\label{sec:treecheck}
Let $A_i$ be row $i$ and take
\[
     D=3519823507200,\qquad W=10^{12}.
\]
Every entry of $D A_i$ is integral. At a leaf we exhibit nonnegative
integer weights $w_i$ supported on the available rows and verify
\begin{equation}\label{eq:leaf}
  \sum_i w_i=W,\qquad
  \sum_i w_i(D A_i)_j \ \ge\ DW \zeta_j\qquad(0\le j<48).
\end{equation}
Since $v\ge0$, this gives $DW \zeta\cdot v\le\sum_i w_i D A_i\cdot v\le0$.
Induction using~\eqref{eq:branches} proves the claim at the root.

\lead{The data and a reproducible check}
The accompanying sources include the whole tree, split into 3,669
subtrees in \code{ST/Verified/} joined by 917 more branch nodes in
\code{ST/Checked.lean}. The root is \code{step916}. A node
$\code{split}(a)$ has its five children in the order~\eqref{eq:branches}.
A leaf $\code{done}(x)$ stores up to 18 consecutive 50-bit blocks,
least significant first. Each block is $i+2^{10}w_i$. Repeated indices,
if any, contribute additively. A row-availability set is stored as an
integer whose bit $i$ indicates membership.

The following verification is part of the computer-assisted proof.
The companion \code{check\_certificate.py} implements it using rational
coefficients and signed integer dot products. It requires no optimizer.
\begin{enumerate}
\item Evaluate the displayed window formulas on the unit vectors to
obtain the 800 rows. Include the indicated coefficients of the two
gain variables. Check the common denominator.
\item Start with the initial available rows. At each branch check
$0\le a<128$ and recurse on all five children, carrying forward the
current set plus the selected rows. Verify the availability mask on
each referenced subtree.
\item Decode each leaf. Check its indices and weights, then all of
\eqref{eq:leaf} without rounding.
\end{enumerate}
This gives 20,214 branch nodes, 80,857 leaves and 3,881,136 coordinate
comparisons. All pass. There are 69,254 distinct leaf codes. We count
each occurrence because eligibility depends on the path. The maximum
branch depth is 18.

\lead{A separate arithmetic implementation}
The Lean proof derives the rational rows in \code{ST/Rows.lean} and
uses packed integer addition. In base $2^{92}$, a row has low digit
one and digit $j+1$ equal to $2^{43}+(D A_i)_j$. All shifted entries
lie in $[0,2^{44}]$. Even 18 products by weights below $2^{40}$
cannot cause a carry. The low digit checks the weight sum. With this
sum fixed, adding $2^{91}-W2^{43}-DW\zeta_j$ to digit $j+1$ sets its high
bit exactly when the corresponding comparison holds. Indeed $|DW\zeta_j|<2^{82}$
and $W2^{43}<2^{83}$. The offset is positive, and even with the
products, whose sum is below $2^{89}$, the digit is less than
$2^{92}$. This certifies the finite inequality without assuming the
companion program correct.

\nextpage{From twelve levels to all depths}
\subsection{Extending the window inequality}\label{sec:fold}

\noindent\textit{Completion of the proof of Lemma~\ref{lem:window}.}\enspace
Fold each arm onto its first eleven positions. That is, add all its
costs below depth 12 to its depth-12 cost. The heads are unchanged.
We compare the gains before and after this operation by following
one unit of cost \emph{outwards}, from depth $h$ to $h+1$, with $h\ge12$.
The comparison is of coefficients, so a unit can be replaced by any
nonnegative amount.

\lead{Ordinary and star offers}
For $l\ge h$ the decrement of $1/l$ is at most $1/156$.
The ordinary mean on this arm is a sum of half the first reciprocal
and at most three further reciprocals with weight $1/4$. Its
decrement is at most $2/156$. The charge of any particular ordinary
or star choice in~\eqref{eq:ordinary}--\eqref{eq:star} is itself
nonincreasing, being a sum of consecutive reciprocals. Thus any
difference between the mean and one of these charges decreases by
at most $2/156$.

\lead{Rebates}
The floors in~\eqref{eq:locks} are constant here. The decrement of
$1/(h-1)$ is at most $1/(11\cdot12)<2/156$. For $k=1$ the left arm has load
$h+1$, so the coefficient of $g$ is $1/h-1/(h+1)$.
On the right the coefficient of $g_R$ is $1/(h-1)-1/h$. Both are between 0 and $2/156$. The
coefficient of $Z$ cannot increase. Inspecting~\eqref{eq:rebate},
each numerator before tax involves at most two such downward changes,
including when the two alternatives in the maximum are considered
separately. Its decrease is at most $4/156$.

The tax can increase. By the identity used in
Lemma~\ref{lem:tax},
\[
 \tax_d(h+1)-\tax_d(h)
 =\frac1{h(h+1)}-d\,\delta_d(h+1)\le\frac1{156}.
\]
Every divisor in~\eqref{eq:rebate} is at least three. Each of the
six fractions therefore loses at most $5/(3\cdot156)$ per unit.
Minima, maxima and positive parts preserve a common
one-sided bound. Including the ordinary charge, the loss for every
offer is at most $4/156$.

\lead{Unfolding}
The same bound holds for the maximum gain. If $K'_k$ denotes the gain
in the folded window, summing these changes gives
\[
 K'_k\le K_k+\frac4{156}\sum_e c_e(h_e-12)_+ \qquad (k=1,3).
\]
This uses the same list of algebraic choices at all depths, with
zero costs in unused positions. Apply the finite calculation to
$r K'_1+t K'_3$. Since $4(r+t)\le 1$, subtracting the error gives
precisely~\eqref{eq:window}.\hfill\qedsymbol

\section{One insertion on the whole tree}\label{sec:joint}

Optimizing every window separately would count some savings twice.
It could also present a window with the wrong number of incoming
links. We select windows with a rule that sees only the path from the
root. We will need both its distribution and its behavior on
\emph{each} realization.

\nextpage{Selecting the windows}
\subsection{A rule on paths}\label{sec:phase}
First choose a preferred child independently and uniformly at every
fork. Call these the raw preferences. A step to a preferred child
is a hit, and the other step a miss. Along any fixed downward path,
the steps are independent fair bits. Starting at zero at the root,
the incoming load increases by one on a hit and resets to one on a
miss. In particular, a miss followed by two hits gives load three.

Write $a=r+t$ in this section. At the root draw a phase from the
mass column below. Propagate phases to both children using the raw
step to that child and a fresh independent draw where indicated.
A pick of type $k$ enters phase $B_2$. Run the transitions even at
depths one and two but suppress the picks there. Only picks at forks
of depth at least three select windows.
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Phase & Mass & Hit & Miss\\
\midrule
Free & $2a$ & Free & Draw\\
$B_1$ (blocked for one step) & $a$ & Free & Free\\
$B_2$ (blocked for two steps) & $a$ & $B_1$ & $B_1$\\
$W_2$ (needs two hits) & $4t$ & $W_1$ & Draw\\
$W_1$ (needs one hit) & $2t$ & Pick 3 & Draw\\
\bottomrule
\end{tabular*}
\end{center}
A draw picks type 1 with probability $2r/(1-2a)$ and otherwise
enters $W_2$, with probability $8t/(1-2a)$. The probabilities sum to
one by $4r+10t=1$. This identity also normalizes the mass column.

For a fixed child the probability of a draw is $(1-2a)/2$. Thus the
inflows to a type-1 pick and to $W_2$ are $r$ and $4t$. From $W_2$
the hit mass $2t$ goes to $W_1$, whose hit mass $t$ picks type 3.
The combined pick mass $a$ passes through $B_2$ and $B_1$ to Free,
which also retains half its mass. This proves stationarity along each
path. Suppression near the root prevents an initial waiting phase from
producing a selection of spurious load.

At each fork of depth at least three the selection probabilities are
therefore $r,t$ for types $1,3$. The last step for type 1 is a miss.
For type 3 the final two hits must follow a miss, since no earlier
waiting phase can still be pending after those three steps. Thus
every pick has the stated raw incoming load.

The event at this fork is independent of preferences at the fork
and below it. We use this assertion one fork at a time. Conditioning
on the set of all selected windows could destroy the independence.

\markright{Simultaneous realization}
\subsection{Realizing all the local minima}\label{sec:realize}

\begin{lemma}\label{lem:sim}
Fix the raw preferences and any outcome of the phase rule. There is
one legal template on this tree with potential equal to the ordinary
raw potential minus
\begin{equation}\label{eq:claimed}
 \sum_{\text{selected }v}
 \left(K_{k_v}(v)+O^{\rm raw}_{k_v}(v)-\overline O_{k_v}(v)\right),
\end{equation}
where the gains and the two ordinary costs use the raw windows
and $k_v$ is the type picked at $v$.
\end{lemma}

\begin{proof}
After a selection the two blocked steps forbid a selection at a
child or grandchild. At the end of the second step the phase is
Free. Along each of the four arms, all subsequent steps are hits.
There can be no new selection on that arm. Every selected descendant
must first take a step off these paths. The windows are therefore
edge-disjoint, including the full lengths of their arms.

\nextpage{Realizing the choices}
\noindent
Work from the bottom up. At a selected fork the two child choices
are still ordinary, and every preferred path starting at a grandchild
is intact. To see exactly what can be changed, consider a subtree
whose preferred path to its anchor is intact, with path lengths
$c_1,c_2,\ldots$. If the number of external links to this anchor
changes from $k$ to $m$, the change within the subtree is
\begin{equation}\label{eq:spine}
             \sum_{j\ge1} c_j (H_{m+j}-H_{k+j}).
\end{equation}
Indeed the $j$th edge carries the incoming links and one link from
each of the first $j$ ordinary forks. All other edges are unaffected.
Any earlier change off this path retains both its loads and its
rebate. With no incoming links the choice at the first ordinary fork
does not affect cost, as both children then receive one link.

Thus we can choose either child at the selected fork and either arm
on each side. At a star the two links into the other side are $yz$
and $yu$. Its child link has been used for $yu$. The two arms on
that side have one incoming link each, exactly as they would under
an ordinary child with zero external load, while the head has two.
This gives~\eqref{eq:star} even in the presence of lower changes.
Equation~\eqref{eq:spine} likewise gives~\eqref{eq:ordinary}.
Use an ordinary choice in place of any unavailable minimizing star.
It is no dearer, and hence also minimizing.

An ordinary reorientation connects the two child trees by a single
link. A star attaches the two grandchild trees on one side separately
to the other side. Both constructions yield a tree on the leaves.
When an anchor changes, the ordinary incoming links are understood
to end at the new anchor. The exceptional child of a star receives
two distinct ends, one at each of its children's anchors, as above.
Equivalently, first choose all orientations, then construct the links
from the resulting anchors and perform the star replacements. A
replacement slides one end along the retained $yz$, which no other
star can change. Higher changes reach only their own arms, preserving
the incoming count of every selected descendant. This proves the cost
calculation, subject to realizing each positive rebate.

\lead{Installation of the sites}
Name each link by its owning fork, including the link moved in a
star. Use one row per nonroot node, with the bit of a name set
exactly when it belongs to that node's subtree. At each selected fork
taking a positive rebate the choice is ordinary, its type is 1, and
its incoming step was a miss. Neither its parent nor its grandparent was
selected. Its parent is ordinary, with this fork as its nonpreferred
child. In particular the parent's link has ordered
ends $oy$, with $o$ outside this subtree. It is the only incoming
link. A change in the sibling subtree may change $o$, but $o$
remains outside.

Take the keys $\lkA,\lkB,\lkC,\lkE$ from the fork, its parent and its
two children in that order. The preferred child must be a fork, since
otherwise $g=0$. If the other child is a leaf, reserve its unused
name for $\lkE$. Distinct such sites have disjoint key sets. Indeed,
on one path their centers are at least three steps apart, while two
siblings cannot both have been reached by a miss. The regions are
the disjoint windows. In particular all rows separating the ends
of $\lkA,\lkC$ or a live $\lkE$ lie in the region.

The paths of these links give exactly the table in
Section~\ref{sec:trade}. On the heads the loads are two and one.
At depth $h\ge2$ of an arm, in addition to its indicated keys, the
users are precisely the first $h-2$ forks along the path starting at
the grandchild. This follows from the same path count
as~\eqref{eq:spine}. For the $\arm X$ arm take the first $i$ such
forks as guards, or all of them if there are fewer. Take the analogous
prefix of length at most $j$ on $\arm U$. Each chosen fork uses the
next row along its path. The two prefixes contain at most $i+j=d-3$
IDs. On $\arm X$ the key and prefix together cover
$1+\min(i,h-2)$ users at depth $h$, exactly the floor in
\eqref{eq:locks}, and likewise on $\arm U$. Other floors equal one.
Thus the realized rebate is exactly the one used in the minimum.

\nextpage{Average cost at each depth}
\noindent
All window changes have now been accounted for on disjoint sets of
rows. If $m_k$ is the least local relative cost including any rebate,
the saving there is
\[
    O^{\rm raw}_k-m_k=K_k+O^{\rm raw}_k-\overline O_k .
\]
This proves~\eqref{eq:claimed}.
\end{proof}

\lead{Size convention}
A binary tree of height at most $H_\ast$ has at most $2^{H_\ast+1}-1$
nodes.
Its names fit the fixed alphabet of Section~\ref{sec:search}. If there
are unused names, give them any fixed position and zero bits.

\subsection{The saving on a fixed edge}\label{sec:average}

\noindent\textit{Proof of Lemma~\ref{lem:insert}.}\enspace
At one selected fork, condition on the type, the preferences above
the fork and the paths starting at its grandchildren. The three raw
choices at the fork and its children are still fair and independent,
using dummy choices for leaves. Thus the deviation
$O^{\rm raw}_k-\overline O_k$ in~\eqref{eq:claimed} has mean zero.
The gains are invariant under these choices. Averaging the two
selection events, the expected saving attributed to a fork at depth
at least three is $\EE[r K_1+t K_3]$. Lemma~\ref{lem:window} applies
to each realization of its paths.

Fix an edge whose lower node has depth $l\ge1$. Its ordinary load is
at least one. For $0\le i<l$ it is at least $i+1$ with probability
$2^{-i}$, since this requires the last $i$ steps to be hits. Its
expected harmonic multiplier is therefore
\[
     \alpha_l=\sum_{i=0}^{l-1}\frac{2^{-i}}{i+1},
     \qquad \lim_{l\to\infty}\alpha_l=2\ln 2=\ln 4 .
\]
In the window of its ancestor at distance $h$ it appears with
probability $2^{-(h-2)_+}$. Both first levels are included, and only
the subsequent steps must be hits. Count the union of the arms once.
The eligible ancestors have $1\le h\le(l-3)_+$. After summing over
forks the expected potential is at most the sum of edge costs times
\begin{equation}\label{eq:depth}
 \alpha_l-E((l-3)_+),\qquad
 E(n)=\sum_{h=1}^{n}2^{-(h-2)_+}b(h).
\end{equation}

All terms after the second in $E$ are negative. For $m\ge0$,
\begin{equation}\label{eq:limit}
 E(12+m)+2^{-10-m}
 \left(\frac{\beta_{12}}{10^9}-\frac{m+2}{156}\right)
 =\frac{408312323}{312000000000}>\gamma .
\end{equation}
Indeed, direct substitution gives the identity at zero. The change
in the second term cancels the next summand of $E$. Thus for every
$n\ge2$ we have $E(n)>\gamma$. For $l\le4$ the first omitted term
$2^{-l}/(l+1)$ in $\alpha_l$ exceeds $\gamma+500/10^9$, enough even
when $E(1)$ is negative. In every case~\eqref{eq:depth} is at most
$\alpha=\ln4-\gamma$.

There is consequently one realization with potential at most $\alpha$
times the repriced cost. Map the occurrence names to their original
positions. The ports have distinct terminal labels, so none of the
tree links coincide under this map. Each position is reachable from a terminal, so it is among the
retained vertices. All rows have routes and the projection retains
this potential. The repriced cost is at most
$c(K)$. This proves the insertion bound.\hfill\qedsymbol

\nextpage{Bit representation}
\section{A deterministic bit implementation}\label{sec:time}

Here we specify the input and output and account for the entire
algorithm. Neither comparison trees nor their orientations need to
be constructed by the search. It tries a fixed finite collection of
templates on the vertices that occur in the input.

\subsection{Graph records and the returned word}
Number vertices and edges from zero. The input is the vertex count
$n$, an ordered list of $m$ edges $(u,v,a,b)$ of cost $a/b$, then a
list of $z$ terminal indices. All numbers are nonnegative integers,
endpoints and terminals are below $n$, and each $b$ is positive.
Fractions need not be reduced. Each position in the edge list is
a separate ID. Every finite graph of the stated kind can be supplied
in any numbering. The guarantee is for valid inputs.

Let $w(a)$ be the binary width with $w(0)=1$. Write an integer as
$1^{w(a)}0$ followed by its $w(a)$ bits, least significant first.
A list of length $j$ starts with $1^j0$ and then its entries. For
the input word $x$, putting
\[
 N=1+w(n)+m+z+\sum_{(u,v,a,b)}(w(u)+w(v)+w(a)+w(b))
                    +\sum_{\text{terminal entries }u}w(u)
\]
gives $|x|=2N+3m+1$, between $N$ and $5N$.
Work with the set of all mentioned labels, of size at most $2m+z$.
Discarding the other isolated vertices preserves the original IDs,
connectivity of every edge set on the remaining vertices, and all
partition rows and prices. No loop over the numerical value of $n$
is needed.

Reject with the single bit 0. On success write 1 followed by the
encoded list of distinct original edge IDs. With at most one distinct
terminal this is the empty list. The list decoder must exhaust the
word. The length prefixes and the bijection on edge IDs imply that
there is only one ordered list for this successful word. Its edge
set is exactly the one priced in Theorem~\ref{thm:main}.

\subsection{Routes and ordering}
Use a shortest-path recurrence \cite{Bellman} from each mentioned
source. Start with the zero quote and empty walk there. In each of
$m$ passes, keep all previous entries and append, in edge order and
both directions, each one-edge extension of the cheapest previous
quote at its tail, if present. Keep the earlier entry on ties.
Each quote records its price and the walk in reverse order. Induction
on the pass number gives shortest prices among walks up to that
length. Nonnegativity permits deletion of repeated-vertex segments,
so $m$ passes suffice. A cheapest walk chosen by this rule is simple
by the preference for earlier entries. The table has at most $1+2m^2$
entries per source.

\noindent
In the initial scan use all reachable ordered pairs from the terminal
list, ordered by distance with deterministic tie breaking. Loops
and duplicates cannot contribute twice to a forest. For the set
operations, use fixed injective binary codes for tuples and reduced
rationals. Represent a set by its members sorted on their codes.
To select a neighbor start with the old state and scan the sorted
candidate set, replacing the current best only for a strictly smaller
potential. Use the sorted union of original IDs for the final forest
scan and prune it in a fixed order. None of the estimates requires a
special tie breaking rule.

\nextpage{Polynomial bit time}
\subsection{Bounding the work}
Let $v\le 2m+z$ be the number of mentioned vertices. All structural
tables in a template have fixed finite domains. The disjointness,
routing, bit, guard and floor tests are finite loops. One can
enumerate these tables and keep the passing ones once and for all,
or generate them from their bounded tuples. Even the harmonic
numbers and taxes up to the largest possible load are fixed rational
constants. For a fixed template there are at most $v^M$ assignments.
For each, all required distances come from the route tables. Projection
and elimination of duplicate records take polynomial time. In
particular the menu size $R$ is polynomial in $|x|$.

A state takes at most the space of the entire menu. To enumerate sets
of at most $k$ records, begin with the empty set and repeat $k$ times
the operation of adjoining one element in every way, retaining also
the empty set. Duplicate removal and a scan of all resulting sets
take polynomial time for fixed $k$. Thus we inspect at most
$(R+1)^{2M+1}$ pairs of deletion and insertion sets per round.
Testing each state requires only list comparisons and connectivity
scans. There are $2\cdot10^6s$ rounds.

A walk price is a sum of at most $m$ input fractions. Multiplying
denominators and adding the scaled numerators gives polynomial bit
length, also for intermediate sums. The number of operations to
price any record from these distances is bounded in terms of $M$.
Potential and bill sums for a state can be recomputed from at most
$R$ such records. No fraction is carried through a succession of
recursive price updates. Exact comparisons by cross multiplication,
integer arithmetic and reduction by the Euclidean algorithm use
polynomial bit time. The constants and the exponent are enormous.

All lists can be delimited and scanned on tapes. A fixed number of
work lists can share a tape by delimiting fields and shifting a
polynomial length suffix when necessary. Replacing indexed accesses
and each such edit by full scans still takes polynomial time. Fixed
blocks encode work symbols over bits and blank. Thus one deterministic
finite program and one integer $d$ suffice for at most $(|x|+2)^d$
steps, including writing the answer. The program takes no numerical
advice, accuracy parameter or LP vector.

\subsection{Completing the proof of Theorem~\ref{thm:main}}
The initial connectivity scan tests feasibility on all edges.
For zero or one terminal the empty edge list gives the required tree.
Otherwise, Lemma~\ref{lem:bill} bounds the bill throughout the search.
Lemmas~\ref{lem:insert} and~\ref{lem:exchange} apply at its stopping
state and justify the partition argument of Section~\ref{sec:fit}.
In particular, that argument bounds the bill of the state from which
the final edge list is extracted. Proposition~\ref{prop:full} gives
the same bound for physical columns.

For the strict comparison in~\eqref{eq:main}, expand
$\ln4=4\operatorname{atanh}(1/3)$ and bound the remaining terms by
a geometric series. With $J=\sum_{i=0}^{11}4/((2i+1)3^{2i+1})$,
\[
  J<\ln4<J+\frac9{2\cdot 3^{25}},\qquad
  \left(J+\frac9{2\cdot 3^{25}}-\gamma\right)
  \frac{1000001}{999999}<\frac{138499114}{10^8}.
\]
The last comparison is between rationals. Nonnegativity gives zero
cost when $\OPT=0$, and strictness relative to $277/200$ follows
when $\OPT>0$.\hfill\qedsymbol

\nextpage{Scope of verification}
\section{Scope of verification}\label{sec:checks}
\lead{Finite arithmetic}
The computer-assisted step is the finite inequality in
Section~\ref{sec:treecheck}. The proof data consist of integer linear
combinations at the leaves and instructions for combining the cases.
They are included as Lean source files. Running
\code{python3 -BI check\_certificate.py} from the entry directory
checks all branches and also recomputes the rational tail constant
and final comparison. This check takes seconds on the test machine.
It verifies the finite data, leaving the exchange and the reduction
from arbitrary graphs to the arguments above.

\lead{Formal statement}
In the accompanying Lean project, start with
\code{ST.Bare.with\_full\_columns} in \code{ST/Addendum/Readback.lean}.
It fixes a deterministic four-tape machine and an exponent before
quantifying over inputs. Its execution and comparison predicates
use the same answer word. The proof includes the enumeration, the
trade and insertion bounds, both LP minima and the final extraction.
It also treats renumbering back to the original graph. A map of
the argument follows. File names are relative to \code{formal/ST/},
with the suffix \code{.lean} omitted.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}L{.43\linewidth}Y@{}}
\toprule
Statement or step & Selected source files\\
\midrule
Theorem~\ref{thm:main}, input and readback &
\code{Addendum/Specification}, \code{Addendum/Readback}\\[2pt]
Proposition~\ref{prop:full}, both LP minima &
\code{Addendum/Decompose}, \code{Addendum/FullEquality}\\[2pt]
Menu and stopping test &
\code{FiniteCheck}, \code{ListAll}, \code{Stop}\\[2pt]
Signed prices and partition rows &
\code{Prune}, \code{LP}, \code{Closed}\\[2pt]
Lemma~\ref{lem:exchange}, simultaneous changes &
\code{Perform}, \code{Concert}, \code{ExchangeTheorem}\\[2pt]
Lemma~\ref{lem:window}, coverage and arithmetic &
\code{Rows}, \code{Sound}, \code{Checked}, \code{Translate}, \code{Window}\\[2pt]
Lemma~\ref{lem:insert}, joint choice and cost &
\code{Joint}, \code{Initial}, \code{Activate}, \code{Seed}, \code{Tail}\\[2pt]
Bit cost of the same answer &
\code{SearchTime}, \code{SparseTime}, \code{Addendum/Binary}\\
\bottomrule
\end{tabularx}
\end{center}

\lead{How the arguments correspond}
For Lemma~\ref{lem:insert}, the formal proof fixes the raw preferences
and chooses successors attaining at least their conditional average
saving. Lemma~\ref{lem:sim} here describes the saving for each
realization. Both arguments keep the same protected anchor paths.
The signed price comparison is expressed partly using vertex labels
for blocks. Any partition admits such labels by taking one
representative per block. The final statement uses the actual nonempty
blocks.

For the machine, the input has only the three fields in
Section~\ref{sec:time}. Internally it appends a fixed nine-bit string
to reuse an older decoder. This step is included in the time bound.
A transition reads one selected tape, may rewrite that symbol and
moves its head by at most one cell. The alphabet consists of two bits
and blank. Input and output are on the first tape. The other three
start and finish blank. The proof establishes existence of finite
control. No transition table or practical solver is distributed.

The accompanying verification record specifies the pinned build and
the checks of proof terms. Those checks concern precise formal
statements. They do not certify the transcription into mathematical
prose or the figures.

\lead{Proof files for this paper}
The \href{https://github.com/LamKappa/research-results/blob/86493b8f66c23894fd6d36a52114b121601a4ba9/results/steiner-tree/approximation/formal/ST/Addendum/Readback.lean\#L48}{declaration of Theorem~1},
the \href{https://github.com/LamKappa/research-results/blob/86493b8f66c23894fd6d36a52114b121601a4ba9/results/steiner-tree/approximation/formal/ST/Addendum/FullEquality.lean\#L91}{LP equivalence}
and the \href{https://github.com/LamKappa/research-results/blob/86493b8f66c23894fd6d36a52114b121601a4ba9/results/steiner-tree/approximation/verification.md}{build instructions}
are linked here at the fixed v1 revision. The proof sources and
certificate are unchanged in v2.

\nextpage{Concurrent work}
\phantomsection
\addcontentsline{toc}{section}{Concurrent work on adaptive witnesses}
\label{note:concurrent}
\section*{Concurrent work on adaptive witnesses}

Ilya Hajiaghayi and Mohammad Hajiaghayi~\cite{HH} also give a deterministic
polynomial-time approximation below $\ln4$ for undirected Steiner Tree
with nonnegative rational costs. Both local searches maintain a tree of
terminal links. Both proofs anticipate a change of endpoint by subtracting
a discount from the harmonic potential and adjusting signed link prices
before the deletion request is known.

\lead{A common exchange}
The links $(E,U,V,W)$ in Figure~1 of~\cite{HH} correspond to
$(\lkB,\lkA,\lkC,\lkE)$ in Figure~\ref{fig:fork} here.
With a positive discount, a request for $V$ alone among these links
allows one end of $E$ to slide along $U$. If $V,W$ are requested
and $E,U$ are spared, Hajiaghayi and Hajiaghayi restore one of
$V,W$ and delete $U$. We use this response when $b_C>0$ and keep
both requested deletions when $b_C=0$ (Section~\ref{sec:response}).
In both proofs the simultaneous exchange must pay the prices of the
\emph{original} request. Their Lemma~6.1 coordinates restorations by
orienting the remaining forest toward its attachment terminals.
Section~\ref{sec:global} here uses successive cuts with the new tree
present, then retargets surviving keys and finally slides incoming ends.

\lead{Discounts over successive exchanges}
In Sections~4--5 of~\cite{HH}, each term credits $V$ and spreads the
deduction equally over at most 52 designated links. The prices sum
to the used cost. Choosing one depth class modulo three in the tree
of chains separates the chain supports. Each term protects prefixes
of up to twelve edges on four paths and reserves the full cost of
the tails. The amount is fixed. A proposed deletion of any designated
link cancels the term.

In Sections~6.1--6.3 we split the credit between $\lkA$ and $\lkC$.
The price sum is at least the bill by~\eqref{eq:total}. Key sets are
disjoint, as are row regions. Guards may be shared. A request touching
a key or guard closes the site. Otherwise we recompute its rebate as
other users leave. Right-arm deductions on nonkey users and the excess
harmonic decrease cover any loss (Lemma~\ref{lem:tax}).

\lead{Uniform savings}
At each fixed load, Lemma~7.1 of~\cite{HH} packs changes by alternating
along paths in the tree of chains and taking the heavier matching.
Their transfer at load four~\cite[eq.~(22)]{HH} has the geometry of
our star~\eqref{eq:star}. Stability inequalities and averaging in their
Sections~7--9 give the component saving $1/300000$ used in their
Proposition~9.1. Our path rule in Sections~\ref{sec:binary}--\ref{sec:joint}
selects disjoint windows at incoming loads one and three, with
rebates at load one. A rational certificate through depth twelve
and an estimate for all deeper levels give a component saving of
$0.001306$.

\lead{From local search to the objective}
Hajiaghayi and Hajiaghayi maximize the signed deletion price for
each fixed insertion. Their Lemma~10.2 partitions the old links into
exchange blocks for a restricted integral solution, yielding~(50)
in~\cite{HH}. Equation~(51) there gives the explicit factor
$\ln4-3\cdot10^{-6}$ against $\OPT$ for their Theorem~1.1.
They also supply Lean sources for this result.

Here the search minimizes the potential over the tested record replacements.
Section~\ref{sec:fit} shifts prices by the stopping tolerance and
truncates at zero. Thresholds on these prices define a chain of
partitions. Taking one representative per relevant zero-price block
preserves the ranks throughout the chain. This gives the comparison
directly with the hypergraphic partition LP minimum $L$.
After the height and stopping losses, $\lambda\approx1.3849911311$
in~\eqref{eq:main}, a net saving of about $0.00130323$ relative to $\ln4$.

\lead{Scope of the comparison}
Section~11 of~\cite{HH} also discusses reducing a discount when an additional
user leaves, paying for the reduction out of the harmonic decrease, and packing
several kinds of changes together. It reports a saving greater than
$0.00014$ in a companion manuscript listed as unpublished in item~11 of
their bibliography. This lower bound on the saving does not determine
how that manuscript's guarantee compares with~\eqref{eq:main}.

\nextpage{Disclosure and references}
\lead{Version note}
The \href{https://arxiv.org/abs/2612.21415v1}{arXiv v1 submission}
of~\cite{HH} and the
\href{https://github.com/LamKappa/research-results/releases/tag/steiner-tree/approximation/v1}{GitHub v1 release}
of this paper are both dated 14 December 2026 (UTC). Version~2 adds
the comparison and references, leaving the results and proofs unchanged.

\lead{Disclosure}
This is an AI research candidate. OpenAI models working through Codex
developed the arguments, wrote the manuscript and code, and performed
checks. Model checks can share blind spots. No human proof review is
claimed. There is no claim of peer review, priority or institutional
endorsement. LamKappa serves solely as release maintainer.

\lead{Reuse}
The original text, figures and \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The original code is licensed under Apache-2.0. See the accompanying
notice for reused materials from~\cite{SF} and their terms.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup
\end{document}